\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=155mm,textheight=239mm,centering]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The toral rank conjecture for three-step nilpotent Lie algebras},pdfauthor={Xiangqian Guo and Weizhao Lu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\n}{\mathfrak n}
\newcommand{\z}{\mathfrak z}
\newcommand{\LL}{\mathfrak l}
\newcommand{\kk}{\Bbbk}
\newcommand{\bb}{b}
\allowdisplaybreaks[1]
\title[The toral rank bound in class three]{The toral rank conjecture for three-step\\ nilpotent Lie algebras}
\author{Xiangqian Guo}
\author{Weizhao Lu}
\date{}
\begin{document}
\begin{abstract}
Let $\mathfrak g$ be a finite-dimensional Lie algebra of nilpotency class at most three over a field of characteristic zero. Write $r=\dim Z(\mathfrak g)$ and $m=\dim\mathfrak g-r$. We prove that the sum of the Betti numbers of $\mathfrak g$ is at least $2^r(9/8)^{m/4}$. In particular, the toral rank conjecture holds in this case, with equality only for abelian Lie algebras. We embed $\mathfrak g$ diagonally into two graded nilpotent Lie algebras. The weighted Euler characteristics of their cochain complexes yield complementary bounds that pass to $\mathfrak g$ after normalization by the dimension of the exterior algebra.
\end{abstract}
\maketitle
\section{Introduction}
Throughout, Lie algebras are finite-dimensional over a field $\kk$ of characteristic zero, and cohomology is taken with trivial coefficients. For a Lie algebra $\n$, put
\[
\bb(\n)=\sum_{j=0}^{\dim\n}\dim_{\kk}H^j(\n;\kk),\qquad \rho(\n)=2^{-\dim\n}\bb(\n).
\]
The Lie algebra version of Halperin's toral rank conjecture~\cite{H} asserts that every nilpotent Lie algebra $\n$ satisfies $\bb(\n)\ge 2^{\dim Z(\n)}$ (see \cite{ACC} and \cite[Remark~3.3]{DS}). Deninger and Singhof \cite{DS} proved the two-step case by estimating the Euler characteristics of the weight spaces of the cochain complex. Tirao \cite{T} sharpened the bound in the two-step case over $\mathbb R$ and $\mathbb C$. Pouseele and Tirao \cite{PT} proved the conjecture for split metabelian Lie algebras.
\par
Ames, Cagliero and Cruz \cite{ACC} exhibited three-step nilpotent Lie algebras for which no grading concentrated in degrees $1,2,3$ yields the conjectured bound by the graded Euler characteristic method. We obtain a bound for all three-step nilpotent Lie algebras without assuming that the given algebra admits a positive grading. We write $\gamma_1\g=\g$ and $\gamma_{i+1}\g=[\g,\gamma_i\g]$.
\begin{theorem}\label{thm:main}
Let $\g$ be a finite-dimensional Lie algebra over a field of characteristic zero such that $\gamma_4\g=0$. Write $\z=Z(\g)$ and $\h=\g/\z$, and set
\[
r=\dim\z,\qquad d=\dim(\h/[\h,\h]),\qquad e=\dim[\h,\h].
\]
Then
\begin{equation}\label{eq:pair}
\frac{\bb(\g)}{2^r}\ge\max\left\{\left(\frac{\sqrt3}{2}\right)^d(\sqrt3)^e,\ \left(1+\frac1{\sqrt2}\right)^{d/2}\left(1-\frac1{\sqrt2}\right)^{e/2}\right\}.
\end{equation}
In particular,
\begin{equation}\label{eq:uniform}
\bb(\g)\ge 2^r(9/8)^{(d+e)/4}.
\end{equation}
\end{theorem}
The two estimates arise from different diagonal embeddings of $\g$. In each construction we duplicate certain vector spaces in a decomposition of $\g$ so that the bracket components acquire compatible weights. The diagonal subalgebra need not be graded in either construction.
\section{Two inequalities for normalized total cohomology}
\begin{lemma}\label{lem:sub}
If $\mathfrak s$ is a subalgebra of a finite-dimensional nilpotent Lie algebra $\LL$, then $\rho(\mathfrak s)\ge\rho(\LL)$.
\end{lemma}
\begin{proof}
Suppose $\mathfrak s\ne\LL$. Choose $j$ maximal with $\gamma_j\LL\not\subseteq\mathfrak s$ and take $v\in\gamma_j\LL\setminus\mathfrak s$. Then $[v,\mathfrak s]\subseteq\gamma_{j+1}\LL\subseteq\mathfrak s$, so $\mathfrak s$ is an ideal of codimension one in $\mathfrak t=\mathfrak s\oplus\kk v$. It suffices to prove $\rho(\mathfrak s)\ge\rho(\mathfrak t)$ and iterate.
\par
We recall the cochain argument for the exact sequence of Dixmier \cite[Proposition~1]{D}. Let $\eta\in\mathfrak t^*$ vanish on $\mathfrak s$ and satisfy $\eta(v)=1$. Since $[\mathfrak t,\mathfrak t]\subseteq\mathfrak s$, we have $d_{\mathfrak t}\eta=0$. For $\alpha\in C^q(\mathfrak s)$, let $\widetilde\alpha$ be its pullback under the linear projection $\mathfrak t\to\mathfrak s$ along $\kk v$. Restriction $C^*(\mathfrak t)\to C^*(\mathfrak s)$ is surjective, and its kernel consists of the cochains $\eta\wedge\widetilde\alpha$. Since $d_{\mathfrak t}\widetilde\alpha-\widetilde{d_{\mathfrak s}\alpha}$ belongs to this kernel,
\[
d_{\mathfrak t}(\eta\wedge\widetilde\alpha)=-\eta\wedge\widetilde{d_{\mathfrak s}\alpha}.
\]
Thus the kernel is the shifted complex $C^{*-1}(\mathfrak s)$ with differential $-d_{\mathfrak s}$. The long exact cohomology sequence gives $\bb(\mathfrak t)\le 2\bb(\mathfrak s)$. Dividing by $2^{\dim\mathfrak t}$ proves the claim.
\end{proof}
The next estimate is a cyclic version of the graded Euler characteristic bound of Deninger and Singhof \cite[Corollary~2.4]{DS}.
\begin{lemma}\label{lem:trace}
Let $N\ge1$ be an integer and let $\LL=\bigoplus_{j\in\mathbb Z/N\mathbb Z}\LL_j$ be a finite-dimensional graded Lie algebra. Put $n_j=\dim\LL_j$. Then
\begin{equation}\label{eq:trace}
\rho(\LL)\ge\prod_{j:\,n_j>0}|\sin(\pi j/N)|^{n_j}.
\end{equation}
\end{lemma}
\begin{proof}
Assign to each dual basis vector the weight of the corresponding homogeneous basis vector of $\LL$, and add weights modulo $N$ on exterior monomials. The bracket rule implies that the Chevalley--Eilenberg differential preserves these weights. Write $C^q_j$ and $H^q_j$ for the resulting components of the cochains and cohomology. For $\xi=\exp(2\pi i/N)$, the Euler characteristic identity in each weight gives
\[
\prod_{j:\,n_j>0}(1-\xi^j)^{n_j}=\sum_{q,j}(-1)^q\xi^j\dim C^q_j=\sum_{q,j}(-1)^q\xi^j\dim H^q_j.
\]
The absolute value of the last sum is at most $\bb(\LL)$. Divide by $2^{\dim\LL}$ and use $|1-\xi^j|=2|\sin(\pi j/N)|$. Since the complex numbers enter only in evaluating integer Euler characteristics, $\kk$ need not contain any prescribed roots of unity.
\end{proof}
For even $N$, a homogeneous subspace of weight $N/2$ contributes a factor of one to \eqref{eq:trace}. In both constructions below we assign this weight to the entire central subspace $\z$.
\section{Two diagonal embeddings}
Retain the notation and hypotheses of Theorem~\ref{thm:main}. The projection $[\g,\g]\to[\h,\h]$ is surjective with kernel $[\g,\g]\cap\z$. Choose a complement $Y$ to this kernel in $[\g,\g]$ and a complement $X$ to $Y\oplus\z$ in $\g$. Thus $\dim X=d$ and $\dim Y=e$. Since $\gamma_4\g=0$, we have $[\g,Y]\subseteq\gamma_3\g\subseteq\z$ and $[Y,Y]\subseteq[\gamma_2\g,\gamma_2\g]\subseteq\gamma_4\g=0$. In the decomposition $\g=X\oplus Y\oplus\z$ the brackets have the form
\begin{equation}\label{eq:input}
[x,x']=a(x,x')+\beta(x,x'),\qquad [x,y]=c(x,y),
\end{equation}
where $x,x'\in X$, $y\in Y$, and $a:\Lambda^2X\to Y$, $\beta:\Lambda^2X\to\z$, $c:X\otimes Y\to\z$. Both components of $[x,x']$ may be nonzero. The Jacobi identity reduces to
\begin{equation}\label{eq:jac}
c(x,a(x',x''))+c(x',a(x'',x))+c(x'',a(x,x'))=0.
\end{equation}
A subscript denotes the image of a vector in a labeled copy of its space. All brackets not specified or determined by skew symmetry and bilinearity are zero. By trilinearity it suffices to check the Jacobi identity on triples whose entries each belong to one of the indicated summands.
\subsection*{First embedding}
Let $\LL_1=X_A\oplus X_B\oplus Y\oplus\z$ with brackets
\[
[x_A,x'_A]=a(x,x'),\qquad [x_A,x'_B]=\tfrac12\beta(x,x'),\qquad [x_A,y]=c(x,y).
\]
Only triples from $X_A$ can yield nonzero iterated brackets, and their Jacobi identity is \eqref{eq:jac}. Moreover, $[\LL_1,\LL_1]\subseteq Y\oplus\z$ and $\gamma_3\LL_1\subseteq\z$, so $\gamma_4\LL_1=0$. The linear map
\[
\iota_1:\g\longrightarrow\LL_1,\qquad x+y+z\longmapsto x_A+x_B+y+z
\]
is injective. Since $\beta$ is alternating, each of the two mixed brackets in $[x_A+x_B,x'_A+x'_B]$ contributes $\beta(x,x')/2$. Thus $\iota_1$ preserves both brackets in \eqref{eq:input}.
\par
Assign $X_A,X_B,Y,\z$ the positive integer weights $1,2,2,3$, respectively. The bracket weights are $2,3,3$. Reducing modulo $6$ and applying Lemmas~\ref{lem:sub} and~\ref{lem:trace}, we obtain
\[
\rho(\g)\ge\rho(\LL_1)\ge\left(\tfrac12\right)^d\left(\tfrac{\sqrt3}{2}\right)^{d+e}.
\]
Since $\bb(\g)/2^r=2^{d+e}\rho(\g)$, this gives the first bound in \eqref{eq:pair}.
\subsection*{Second embedding}
Let $\LL_2=X_A\oplus X_B\oplus Y_P\oplus Y_Q\oplus\z$ with brackets
\begin{align*}
[x_A,x'_A]&=a(x,x')_P,& [x_A,x'_B]&=\tfrac12 a(x,x')_Q,& [x_B,x'_B]&=\beta(x,x'),\\
[x_B,y_P]&=\tfrac13 c(x,y),& [x_A,y_Q]&=\tfrac23 c(x,y).
\end{align*}
A nonzero iterated bracket requires an inner bracket in $Y_P$ followed by an entry in $X_B$, or an inner bracket in $Y_Q$ followed by an entry in $X_A$. Hence only triples of type $(X_A,X_A,X_B)$ need to be checked. For $(x_A,x'_A,x''_B)$ the three terms of the Jacobi sum are
\[
\tfrac13 c(x,a(x',x'')),\qquad \tfrac13 c(x',a(x'',x)),\qquad \tfrac13 c(x'',a(x,x')).
\]
Here the first two coefficients are $\tfrac12\cdot\tfrac23=\tfrac13$, and the second term uses the alternation of $a$. The sum vanishes by \eqref{eq:jac}. As $\gamma_3\LL_2\subseteq\z$, we have $\gamma_4\LL_2=0$. The linear map
\[
\iota_2:\g\longrightarrow\LL_2,\qquad x+y+z\longmapsto x_A+x_B+y_P+y_Q+z
\]
is injective and preserves brackets. Indeed, the two mixed brackets in $[\iota_2(x),\iota_2(x')]$ add to $a(x,x')_Q$, while $[\iota_2(x),\iota_2(y)]=(\tfrac13+\tfrac23)c(x,y)$.
\par
The positive integer weights $1,2,2,3,4$ on $X_A,X_B,Y_P,Y_Q,\z$, respectively, respect all five brackets. Multiplying by $5$ and reducing modulo $8$ gives the weights $5,2,2,7,4$. Lemmas~\ref{lem:sub} and~\ref{lem:trace} now give
\[
\rho(\g)\ge\rho(\LL_2)\ge\left(\frac{\cos(\pi/8)}{\sqrt2}\right)^d\left(\frac{\sin(\pi/8)}{\sqrt2}\right)^e.
\]
Multiplication by $2^{d+e}$ and the half-angle identities give the second bound in \eqref{eq:pair}.
\section{Comparison of the estimates}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Write $A(d,e)$ and $B(d,e)$ for the two expressions in the maximum in \eqref{eq:pair}, in the order given, and put $T(d,e)=(9/8)^{(d+e)/4}$. If $d\le 3e$, then
\[
\frac{A(d,e)}{T(d,e)}=2^{(3e-d)/4}\ge1.
\]
For the other range, observe that
\[
B(3e,e)=\left(\frac{1+\sqrt2}{2}\right)^e\ge(9/8)^e=T(3e,e).
\]
Each unit increase in $d$ at fixed $e$ multiplies $B(d,e)$ by $\sqrt{1+1/\sqrt2}>(9/8)^{1/4}$. Hence $B(d,e)\ge T(d,e)$ for $d\ge3e$. This proves \eqref{eq:uniform}.
\end{proof}
\newpage
\begin{corollary}
Among Lie algebras of nilpotency class at most three, equality $\bb(\g)=2^{\dim Z(\g)}$ holds precisely for the abelian Lie algebras.
\end{corollary}
\begin{proof}
If $\g$ is nonabelian, then $d+e>0$ and \eqref{eq:uniform} gives $\bb(\g)>2^r$. If $\g$ is abelian, the cochain differential vanishes.
\end{proof}
\begin{remark}[A stronger uniform bound]\label{rem:stronger}
Set
\[
\lambda=\frac{\log(1+\sqrt2)}{\log(2(1+\sqrt2))},\qquad C=\left(\frac{\sqrt3}{2}\right)^\lambda\left(1+\frac1{\sqrt2}\right)^{(1-\lambda)/2}.
\]
Then $\bb(\g)\ge 2^r C^{d+e}$, where $C\approx1.037899059$.
\par
Indeed, denote the two expressions in \eqref{eq:pair} by $A(d,e)=u^dv^e$ and $B(d,e)=s^dt^e$, respectively. Since $u/v=1/2$ and $s/t=1+\sqrt2$, the choice of $\lambda$ gives
\[
\frac{u^\lambda s^{1-\lambda}}{v^\lambda t^{1-\lambda}}=2^{-\lambda}(1+\sqrt2)^{1-\lambda}=1.
\]
Both the numerator and the denominator equal $C$. As $0<\lambda<1$, it follows from \eqref{eq:pair} that
\[
\frac{\bb(\g)}{2^r}\ge A(d,e)^\lambda B(d,e)^{1-\lambda}=C^{d+e}.
\]
Evaluating this identity of exponential functions at $(d,e)=(3,1)$ yields
\[
C^4=\left(\frac98\right)^\lambda\left(\frac{1+\sqrt2}{2}\right)^{1-\lambda}>\frac98.
\]
Thus the bound strictly improves \eqref{eq:uniform} whenever $\g$ is nonabelian.
\end{remark}
\begin{remark}
In nilpotency class four, $[X,Y]$ can have noncentral components and $[Y,Y]$ can be nonzero. The Jacobi identity then need not reduce to \eqref{eq:jac}, and the two constructions above do not apply in general.
\end{remark}
\section*{\texorpdfstring{\normalfont\bfseries Use of generative AI}{Use of generative AI}}
OpenAI Codex developed the two diagonal embeddings and the proof of the main theorem and drafted the original manuscript. ChatGPT (OpenAI) was also used to check the arguments, derive the improved uniform bound, and revise the exposition.


\begin{thebibliography}{9}
\bibitem{ACC} G.~Ames, L.~Cagliero and M.~Cruz, \emph{Some remarks on graded nilpotent Lie algebras and the toral rank conjecture}, J. Algebra Appl. \textbf{14} (2015), no.~2, 1550024, 13~pp. \href{https://doi.org/10.1142/S0219498815500243}{doi:10.1142/S0219498815500243}.
\bibitem{DS} C.~Deninger and W.~Singhof, \emph{On the cohomology of nilpotent Lie algebras}, Bull. Soc. Math. France \textbf{116} (1988), no.~1, 3--14. \href{https://doi.org/10.24033/bsmf.2087}{doi:10.24033/bsmf.2087}.
\bibitem{D} J.~Dixmier, \emph{Cohomologie des alg\`{e}bres de Lie nilpotentes}, Acta Sci. Math. (Szeged) \textbf{16} (1955), nos.~3--4, \href{https://acta.bibl.u-szeged.hu/13787/}{246--250}.
\bibitem{H} S.~Halperin, \emph{Rational homotopy and torus actions}, in \emph{Aspects of Topology} (I.~M.~James and E.~H.~Kronheimer, eds.), London Math. Soc. Lecture Note Ser. \textbf{93}, Cambridge Univ. Press, Cambridge, 1985, 293--306. \href{https://doi.org/10.1017/CBO9781107359925.015}{doi:10.1017/CBO9781107359925.015}.
\bibitem{PT} H.~Pouseele and P.~Tirao, \emph{Constructing Lie algebra homology classes}, J. Algebra \textbf{292} (2005), no.~2, 585--591. \href{https://doi.org/10.1016/j.jalgebra.2005.01.016}{doi:10.1016/j.jalgebra.2005.01.016}.
\bibitem{T} P.~Tirao, \emph{A refinement of the toral rank conjecture for 2-step nilpotent Lie algebras}, Proc. Amer. Math. Soc. \textbf{128} (2000), no.~10, 2875--2878. \href{https://doi.org/10.1090/S0002-9939-00-05366-1}{doi:10.1090/S0002-9939-00-05366-1}.
\end{thebibliography}
\end{document}